\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=27mm,headheight=14pt,headsep=8mm,footskip=13mm]{geometry}
\usepackage{fancyhdr}
\usepackage[hidelinks,hyperfootnotes=false]{hyperref}
\hypersetup{
  pdftitle={An Alternative Proof of Melfi's Conjecture on Practical Numbers},
  pdfsubject={Number theory. MSC 2020: 11A25, 11N25},
  pdfkeywords={practical numbers, practical quintuples, cyclotomic polynomials}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\ph}{\varphi}
\title{\vspace{-1.45em}\bfseries An Alternative Proof of Melfi's Conjecture\\[2pt]on Practical Numbers}
\author{}
\date{}

\begin{document}
\maketitle
\vspace{-2.5em}
\begingroup
\renewcommand{\thefootnote}{}
\endgroup
\begin{abstract}
We give an elementary proof of Melfi's conjecture that there are
infinitely many integers $n$ for which $n-6$, $n-2$, $n$, $n+2$ and
$n+6$ are all practical. Our centers have the form $n=2\cdot9^a$ with $a$ odd.
Using cyclotomic factorizations, we construct two families of exponents
$a$ and $b$ for which $2(9^a\pm1)$ and $6(3^b\pm1)$, respectively, are
practical for both signs. We then use an arithmetic progression of
inverses modulo a square to choose $a$ and $b$ satisfying $2a-b=1$.
\end{abstract}

\section*{Introduction}
A positive integer $N$ is \emph{practical} if every integer from $1$ to $N$
is a sum of distinct positive divisors of $N$. This notion is due to
Srinivasan~\cite{srinivasan}.

Melfi~\cite[Theorem~2]{triples} proved that there are infinitely many
integers $n$ for which $n-2$, $n$ and $n+2$ are all practical.
Four consecutive even integers greater than $2$ cannot all be practical
\cite[p.~725]{quintuples}. Thus neither $n-4$ nor $n+4$ can be added
to such a triple when $n>6$. Melfi~\cite[Conjecture~8]{survey}
conjectured that infinitely many such triples can be extended by
adjoining both $n-6$ and $n+6$. The first example is $12,16,18,20,24$.

For each positive integer $k$, one can construct a set of $k$ integers with
infinitely many translates consisting entirely of practical numbers
\cite{clusters}. In Melfi's problem the five offsets are prescribed.
In~\cite[Conjecture~4 and Theorem~1]{quintuples}, Melfi considered
centers of the form $2\cdot3^e$. He showed that it suffices to find
small positive odd solutions of a linear Diophantine equation for
infinitely many pairs of coefficients from two specified sequences.

An earlier proof in Lean~4, recorded by Left to Solve~\cite{lean},
starts with a pair of exponents $e,f$ satisfying $e-f=1$ and iterates
the map $(e,f)\mapsto(e(1+180f),f(1+180e))$. We use modular inverses
to construct a family of centers disjoint from the one in~\cite{lean}.

\begin{theorem}\label{thm}
For infinitely many odd positive integers $a$, the five integers
\[
             n-6,\qquad n-2,\qquad n,\qquad n+2,\qquad n+6
             \qquad (n=2\cdot 9^a)
\]
are all practical.
\end{theorem}

\noindent
The choice of the center reduces Melfi's conjecture to two related exponent
problems. Put $b=2a-1$. Then
\begin{equation}\label{eq:shift}
 n\pm2=2(9^a\pm1),\qquad n\pm6=6(3^b\pm1),\qquad 2a-b=1.
\end{equation}
The center itself is practical for every $a$. We first find two initial
exponents for which the two signs work, and show how to enlarge either
exponent by a new prime power. The main point is to arrange $2a-b=1$
while keeping the prime factors introduced at each step sufficiently small.
We do this by varying a modular inverse along an arithmetic progression
modulo a square.

\newpage
\section{Divisor sums and cyclotomic factors}

Write $\sigma(N)=\sum_{d\mid N}d$. The following multiplication rule
appears in Melfi~\cite[Lemma~1]{quintuples}. For completeness, we
include a proof of the characterization of practical numbers due to
Stewart~\cite{stewart} and Sierpi\'nski~\cite{sierpinski} from which
the rule follows.
\begin{lemma}\label{lem:mult}
If $N$ is practical and $t$ is an integer with $1\le t\le \sigma(N)+1$,
then $Nt$ is practical.
There is no coprimality requirement.
\end{lemma}
\begin{proof}
List the prime factors of $N$ with multiplicity in nondecreasing order.
The necessary and sufficient condition for practicality is that each
prime $p$ in this list satisfy $p\le \sigma(M)+1$, where $M$ is the
product of the earlier primes. Indeed, if this fails, every divisor of
$N$ less than $p$ divides $M$, since every prime power of $N$ supported
on primes less than $p$ is already present in $M$. Hence
$\sigma(M)+1<p\le N$ cannot be represented.

For sufficiency, process equal primes together. Suppose the divisors of
$M$ represent all integers from $0$ through $\sigma(M)$ and the next
block is $p^e$. Since $p\nmid M$, the sets $p^j\{d:d\mid M\}$ for
$0\le j\le e$ are disjoint. At step $j\ge1$ the earlier sets already
represent every integer from $0$ through
\[
 \sigma(M)(1+p+\cdots+p^{j-1})\ge(p-1)(1+p+\cdots+p^{j-1})=p^j-1.
\]
The new set represents $p^j t$ for $0\le t\le\sigma(M)$. The resulting
intervals leave no gap and reach $\sigma(M)(1+p+\cdots+p^j)$.
Induction from $M=1$ proves sufficiency.

Append the prime factors of $t$ in any order. Each is at most
$\sigma(N)+1$, so all inequalities still hold. For adjacent primes
$p>q$ after a prefix of product $M$, we have
$q<p\le\sigma(M)+1\le\sigma(Mq)+1$. Thus the order $q,p$ is also
permitted, and all later prefix products are unchanged. Sorting proves
the lemma.
\end{proof}

\noindent
For odd $h$ and $x\ge3$, the cyclotomic polynomials give
\begin{equation}\label{eq:phi}
 x^h-1=\prod_{d\mid h}|\Phi_d(x)|,\qquad
 x^h+1=\prod_{d\mid h}|\Phi_d(-x)|.
\end{equation}
Both signs satisfy the same estimate
\begin{equation}\label{eq:size}
 x^{\ph(d)-1}<|\Phi_d(\pm x)|<x^{\ph(d)+1},
\end{equation}
where $\ph$ is Euler's totient function. For $z=\pm x$, M\"obius
inversion gives
\[
 \log|\Phi_d(z)|-\ph(d)\log x
   =\sum_{k\mid d}\mu(d/k)\log |1-z^{-k}|.
\]
Since $|\log |1-z^{-k}||\le-\log(1-x^{-k})$, we obtain
\[
 \left|\log|\Phi_d(\pm x)|-\ph(d)\log x\right|
 \le \sum_{k\ge1}-\log(1-x^{-k})
 \le \sum_{k\ge1}\frac{1}{x^k-1}
 \le \frac{x}{(x-1)^2}\le\frac34<\log x .
\]
To bound the second series we used
$1/(x^k-1)\le x^{-k}/(1-1/x)$.

\section{Enlarging an exponent}

For $(x,c)=(9,2)$ or $(3,6)$, call an odd integer $h\ge 400$ \emph{admissible}
for $(x,c)$ if both $c(x^h-1)$ and $c(x^h+1)$ are practical and its divisors
can be ordered as $d_1,\ldots,d_k$ so that, with $w_i=\ph(d_i)$,
\begin{equation}\label{eq:def}
 E_i:=w_i+1-\sum_{\ell<i}(w_\ell-1)\le8\qquad(1\le i\le k).
\end{equation}
The condition $E_i\le0$ gives, for either $z=x$ or $z=-x$,
\[
 |\Phi_{d_i}(z)|<x^{w_i+1}\le x^{\sum_{\ell<i}(w_\ell-1)}
 <\prod_{\ell<i}|\Phi_{d_\ell}(z)|.
\]
Thus Lemma~\ref{lem:mult} allows this factor whenever the running
product including $c$ is practical. The weaker bound $E_i\le8$ will
suffice for enlarging the exponent.

\begin{lemma}\label{lem:grow}
Suppose $h$ is admissible for $(x,c)$ and $p$ is an odd prime with
$p\nmid h$ and $p\le h/10$. Then $hp^e$ is admissible for $(x,c)$
for every integer $e\ge1$.
\end{lemma}
\begin{proof}
Retain the divisor order for $h$ and append the lists
\[
 p^j d_1,\ldots,p^j d_k\qquad (j=1,\ldots,e)
\]
in order of increasing $j$. For the $j$th list put $\lambda=\ph(p^j)$.
Its weights are $\lambda w_i$. The earlier lists together contain all
divisors of $hp^{j-1}$, so their total contribution to the sum in
\eqref{eq:def} is
\[
 hp^{j-1}-jk\ \ge\ p^{j-1}(h-k).
\]
Here $\sum_{d\mid m}\ph(d)=m$ and $j\le p^{j-1}$. Substituting the
weights $\lambda w_i$ in \eqref{eq:def} gives the exact identity
\[
 E_{\rm new}=\lambda E_i-i(\lambda-1)-(hp^{j-1}-jk)
 \le p^{j-1}\bigl(8(p-1)-h+k\bigr)<0,
\]
since $k\le 2\sqrt h\le h/10$ and $p\le h/10$. For each sign we start
with the entire practical product $c(x^h\pm1)$. Every appended factor
is allowed, and the original $E_i$ are unchanged.
\end{proof}

\section{Two coprime initial exponents}
\begin{lemma}\label{lem:seeds}
The numbers
\[
 A_0=3\cdot7\cdot13\cdot17=4641,\qquad
 B_0=5\cdot11\prod_{\substack{19\le p\le83\\p\ {\rm prime}}}p
\]
are admissible for $(9,2)$ and $(3,6)$, respectively.
\end{lemma}
\begin{proof}
For $A_0$ begin with divisors $1,3,7,13$, and for $B_0$ begin with
$1,5,11,19$. The following table gives the product of $c$ and the first
four factors of \eqref{eq:phi}, split into smaller factors and ordered
for multiplication. Each identity follows by using
$\Phi_p(z)=(z^p-1)/(z-1)$ for the three prime indices.
\begin{center}
\small
\begin{tabular}{@{}cl@{}}
\toprule
Target & Product for the first four indices, including $c$\\
\midrule
$2(9^{A_0}-1)$ & $16\cdot7\cdot13\cdot547\cdot1093\cdot398581\cdot797161$\\
$2(9^{A_0}+1)$ & $20\cdot29\cdot73\cdot16493\cdot53\cdot4795973261$\\
$6(3^{B_0}-1)$ & $12\cdot11\cdot11\cdot23\cdot3851\cdot1597\cdot363889$\\
$6(3^{B_0}+1)$ & $24\cdot61\cdot67\cdot661\cdot2851\cdot101917$\\
\bottomrule
\end{tabular}
\end{center}
The first numbers $16,20,12,24$ satisfy the prime criterion of
Lemma~\ref{lem:mult}. Every subsequent multiplier
is at most the running product except for $29$ after $20$ and $61$ after
$24$. These are allowed since $\sigma(20)=42$ and $\sigma(24)=60$.
Thus the four initial products are practical. The initial values of $E_i$
are $(2,3,6,7)$ for $A_0$ and $(2,5,8,7)$ for $B_0$. We give orders with
$E_i\le0$ for all remaining entries.

\smallskip
\noindent\emph{The divisors of $A_0$.}
In nondecreasing order the weights are
\[
 1,2,6,12,12,16,24,32,72,96,144,192,192,384,1152,2304.
\]
Use $13$ before $21$ at the tie. Substitution in \eqref{eq:def} gives
$E_i\le-4$ from the fifth entry onwards.

\smallskip
\noindent\emph{The divisors of $B_0$.}
Let $v_1,\ldots,v_{16}$ be the values $p-1$ for the primes from $19$ to
$83$, in order. They are
\[
 18,22,28,30,36,40,42,46,52,58,60,66,70,72,78,82.
\]
Each subset of these entries, of product $W$, contributes four weights
\begin{equation}\label{eq:block}
                         W,\quad 4W,\quad 10W,\quad 40W
\end{equation}
according as the part of the divisor supported on $5,11$ is $1,5,11,55$.
Products from distinct subsets are counted separately.

First handle the empty set and all singletons, in the following order
of weights. Each parenthesized list is taken in increasing $i$.
\[
 1,4,10,\quad (v_i),\quad 40,\quad(4v_i),\quad(10v_i),\quad(40v_i).
\]
After $1,4,10,18$, the sum of $w-1$ is $29\ge22+1$. Each further
$v_i$ adds at least $21$ while successive weights increase by at most
$6$. Since $\sum_i v_i=800$, the sum of $w-1$ is $796$ before the
standalone $40$ and $835$ after it. This exceeds $10\cdot82+1$,
covering $(4v_i)$ and $(10v_i)$. These two lists bring the sum to
$12003>40\cdot82+1$, which covers $(40v_i)$.

For the subsets of size at least two, take the blocks \eqref{eq:block}
in order of nondecreasing product $W$, breaking ties arbitrarily. Write
$S(W)$ for the sum of the products of \emph{all} subsets with product
strictly less than $W$, including the empty product. We claim that
\begin{equation}\label{eq:subset}
                          S(W)>\frac7{15}W.
\end{equation}
If the subset is not an initial segment of the list, some selected
$v_i$ has its immediate predecessor missing. Replacing $v_i$ by
$v_{i-1}$ gives a smaller product at least $11W/14>3W/4$, by the
displayed list.

For an initial segment of length $2\le k\le15$, remove $v_1$ and $v_i$
with $2\le i\le k$, and insert $v_j$ with $j>k$. Each of the resulting
$(k-1)(16-k)\ge14$ distinct subsets has product less than $W$, since
$82<18\cdot22$, and greater than $W/18$, since $v_j>v_i$.
For the full set, direct multiplication gives
\[
 1+\frac{S(W)}{W}
 =\prod_{i=1}^{16}\frac{v_i+1}{v_i}
 =\frac{523132780335891268252578829}{356294895811418526842880000}
 >\frac{22}{15}.
\]
This proves \eqref{eq:subset} in every case.

For every $U<W$ all four corresponding entries have already appeared,
including those for the empty set and the singletons. Their contribution
per subset to the sum of $w-1$ is $55U-4$. This is at least $54U$ for $U\ge18$, and equals $51$ for the
empty set. Consequently the sum available before the block of product
$W$ is at least
\[
                 54S(W)-3>\frac{126}{5}W-3>25W+4,
\]
since $W\ge18\cdot22$. For the four entries of \eqref{eq:block}, the
amounts needed from before the block to ensure $E_i\le0$ are respectively
$W+1$, $3W+2$, $5W+3$ and $25W+4$. This completes the check of the order
for $B_0$ and proves the lemma.
\end{proof}

\section{Choosing the exponents simultaneously}

We will enlarge $A_0$ and $B_0$ separately by powers of $89$ and $97$.
The next lemma supplies the extra factors needed to satisfy the linear
equation in \eqref{eq:shift}. It is useful to split the multiplier of
$A$ into $m$ and $q$. After adjoining the prime factors of $m$, we can
allow prime factors as large as $Am/10$.

\begin{lemma}\label{lem:balance}
For every sufficiently large integer $j$, put $B=B_0\,97^{2j-1}$.
There exist $A=A_0\,89^i$ with $i\ge1$ and positive odd integers $m,q,r$
such that
\begin{gather}
        2Amq-Br=1,\qquad \gcd(mq,A)=\gcd(r,B)=1,\label{eq:target}\\
 p\le A/10\ \text{for every prime }p\mid m,\qquad
 q\le Am/10,\qquad r\le B/10. \label{eq:limits}
\end{gather}
\end{lemma}

\begin{proof}
Put
\[
 R=B_0\cdot97,\qquad L=B_0\,97^j,\qquad H=2A_0\cdot89,\qquad V=4000HR.
\]
Here $R,H,V$ are fixed, $L^2=BR$, and $\gcd(H,L)=1$. The product of the
distinct primes of $L$ or $B$ is $R$.

\smallskip
\noindent\emph{Choice of scale.}
Choose $i$ maximal subject to $A=A_0\,89^i\le B/(HVL)$. Such an $i\ge1$
exists for large $j$ because $B/L=L/R=97^{j-1}$. Thus
\begin{equation}\label{eq:A}
 \frac{L}{89HVR}=\frac{B}{89HVL}<A\le\frac{B}{HVL}=\frac{L}{HVR}.
\end{equation}
For integers $0\le u<L$ and $V\le v<2V$ let $m=1+H(u+Lv)$.
Quotient and remainder on dividing $(m-1)/H$ by $L$ recover $v,u$.
In particular these $m$ are distinct. Since $HVL<m\le2HVL$, we have
\begin{equation}\label{eq:Am}
                           B/89<Am\le 2B .
\end{equation}

\noindent\emph{The required congruence.}
We seek $q=1+Hz$ with $0\le z<2L^2/V$ and
\begin{equation}\label{eq:inv}
       mq\equiv C\pmod{L^2},\qquad C\equiv (1+B)(2A)^{-1}\pmod{L^2}.
\end{equation}
Every prime of $L$ divides $B$ and none divides $2A$, so $C$ is a unit.
The choice of modulus ensures $2Amq-1\equiv B\pmod{BR}$, which will
give both integrality of $r$ and $r\equiv1\pmod R$.

\smallskip
\noindent\emph{A progression of inverses.}
Fix $u$ such that $m_0=1+Hu$ is a unit modulo $L$. For every integer
$v$, including $0$, let $z_v$ be the representative in $[0,L^2)$ of
\[
 H^{-1}\bigl(C(m_0+HLv)^{-1}-1\bigr)\pmod{L^2}.
\]
This solves the congruence for $z$ uniquely modulo $L^2$. Multiplication
shows that
\[
 (m_0+HLv)^{-1}\equiv m_0^{-1}-HLv\,m_0^{-2}\pmod{L^2},
\]
since $(HLv)^2$ is divisible by $L^2$. Subtracting the expression for
$z_0$ cancels the constant term and gives
\begin{equation}\label{eq:progress}
 z_v\equiv z_0+Lsv\pmod{L^2},\qquad s\equiv-Cm_0^{-2}\pmod L .
\end{equation}
We shall arrange $1/V\le s/L\le2/V$. Then the progression of
$z_v/L^2$ modulo $1$ enters $[0,2/V)$ in our prescribed range of $v$.

\noindent\emph{Realizing the steps.}
Take all integers $s$ satisfying
\begin{equation}\label{eq:s}
           L/V\le s\le2L/V,\qquad s\equiv-C\pmod R .
\end{equation}
Their number is at least $L/(VR)-1\ge L/(2VR)$ for large $j$, uniformly
in $C$. They are distinct modulo $L$ since $V>2$. Each is a unit modulo
$L$, since its reduction modulo $R$ is a unit.

We need $(1+Hu)^2\equiv-Cs^{-1}\pmod L$. Put $T\equiv-Cs^{-1}\pmod L$.
By \eqref{eq:s}, $T\equiv1\pmod R$. An explicit square root is available.
Let $D=L/R=97^{j-1}$. Then
\[
 T^D\equiv1\pmod L,\qquad y=T^{(D+1)/2}\quad\Longrightarrow\quad
 y^2\equiv T\pmod L .
\]
Indeed, if $w\equiv1\pmod{B_0\,97^t}$ with $t\ge1$, then
$w^{97}-1=(w-1)(1+w+\cdots+w^{96})$ is divisible by $B_0\,97^{t+1}$,
since the second factor is divisible by $97$. Start at $w=T$, $t=1$
and iterate $j-1$ times. The exponent $(D+1)/2$ is integral since $D$
is odd.

Choose the unique $0\le u<L$ such that $1+Hu\equiv y\pmod L$. This is
possible since $H$ is a unit, and the chosen $m_0$ is also a unit. Its
step in \eqref{eq:progress} equals $s$ modulo $L$. One $u$ determines
only one step modulo $L$, so different $s$ give different $u$.

\smallskip
\noindent\emph{Hitting the required interval.}
Put $x=z_V/L^2$ and $\delta=s/L$. If $x<2/V$, take $v=V$. Otherwise
\[
 x+(V-1)\delta\ge 2/V+(V-1)/V>1.
\]
Take the least integer $k\ge1$ with $x+k\delta\ge1$. Then $k\le V-1$
and $0\le x+k\delta-1<\delta\le 2/V$. By \eqref{eq:progress},
$v=V+k$ works, even if the crossing lands exactly on an integer.
Thus we obtain at least $L/(2VR)$ distinct $m$ with
$0\le z_v<2L^2/V$.

\smallskip
\noindent\emph{Discarding large prime factors.}
If $p\mid m$ is prime and $p>A/10$, then by \eqref{eq:A},
\[
       \frac{m}{p}<\frac{20HVL}{A}<1780H^2V^2R=:K .
\]
Both $K$ and $2HV$ are fixed. Consequently the number of excluded
integers, even in the entire interval $1\le m\le2HVL$, is at most
\[
 \sum_{1\le d<K}\pi(2HVL/d)\le K\pi(2HVL)=o(L),
\]
where $\pi(X)$ counts primes up to $X$. No distributional assumption
on the candidates is needed.

For completeness, fix $y\ge2$ and put $P=\prod_{p\le y}p$, with
products taken over primes. Except for at most $\pi(y)$ primes, every
prime is coprime to $P$. Counting full periods and one possible
incomplete period gives
\[
 \pi(X)\le\pi(y)+(\lfloor X/P\rfloor+1)\ph(P),\qquad
 \limsup_{X\to\infty}\frac{\pi(X)}X\le\prod_{p\le y}(1-1/p).
\]
Expanding the reciprocal product as geometric series includes $1/n$
for every $n\le y$. The harmonic series diverges, so letting $y$ tend
to infinity proves $\pi(X)=o(X)$.

The number left is at least $L/(2VR)-o(L)>0$ for every sufficiently
large $j$. Take a remaining $m$ and its $z=z_v$, and put $q=1+Hz$.
Using $L^2=BR$, $V=4000HR$, $B\ge2000$ and \eqref{eq:Am}, we get
\[
 q<1+\frac{2HL^2}{V}=1+\frac{B}{2000}
   \le\frac B{1000}<\frac B{890}<\frac{Am}{10}.
\]
By \eqref{eq:inv}, for some integer $t$ we have
\[
 2Amq-1=B+tBR,\qquad r=\frac{2Amq-1}{B}=1+tR.
\]
This integer is positive, and it is odd because the numerator and
denominator are odd. Moreover, $r<2Amq/B\le4q\le B/250<B/10$.
As every prime of $B$ divides $R$, we have $\gcd(r,B)=1$. The numbers
$m,q$ are odd and coprime to $A$ since they are $1$ modulo $H$, and
$H$ contains $2$ and all primes of $A$. This proves the lemma.
\end{proof}

\section{Completion of the proof}
\begin{proof}[Proof of Theorem~\ref{thm}]
Fix a sufficiently large $j$ and take $A,B,m,q,r$ as in
Lemma~\ref{lem:balance}. Since $89\nmid A_0$, $97\nmid B_0$,
$89\le A_0/10$ and $97\le B_0/10$, Lemmas~\ref{lem:grow}
and~\ref{lem:seeds} make $A,B$ admissible for $(9,2),(3,6)$ respectively.

To account for primes shared by $m$ and $q$, write
\[
 M=\prod_{p\mid m}p^{\nu_p(mq)},\qquad Q=mq/M,
\]
where $\nu_p$ denotes the exponent of $p$ and the product is over
primes. Then $m\mid M$, $Q\mid q$ and $\gcd(M,Q)=1$. Starting with $A$,
adjoin each prime power of $M$ by Lemma~\ref{lem:grow}. Its prime is
at most $A/10$ and absent from the current exponent. The exponent
reached is $AM\ge Am$. Every prime of $Q$ is new and at most
$q\le Am/10$. Thus we can adjoin the prime powers of $Q$ to reach
$a=Amq$. Likewise $b=Br$ is admissible since $\gcd(r,B)=1$ and
$r\le B/10$.

Now $a$ is odd, $b=2a-1$, and \eqref{eq:shift} gives all four neighbors.
The center $2\cdot3^{2a}$ is practical by repeated multiplication by $3$
starting at $2$, using Lemma~\ref{lem:mult}. Finally $b\ge B\to\infty$,
giving infinitely many distinct centers.
\end{proof}

\medskip
\noindent\textit{Remark.}
In the construction of~\cite{lean}, the initial exponent $e$ in
$2\cdot3^e$ is divisible by $10$ (see the definitions of \texttt{Iv}
and \texttt{R0} in \texttt{Rec67}). The recurrence in the introduction
preserves this divisibility. Thus, on writing $e=2a$, we have $5\mid a$.
In our construction, $5\mid B_0$ and $2a-1=Br$, so $a\equiv3\pmod5$.
Hence the two families of centers are disjoint.

\medskip
\noindent\textbf{AI disclosure.}
OpenAI's ChatGPT was used to develop and check the proof and to prepare
the manuscript.

\end{document}